\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Zp}{\mathbf Z_p}
\title{Simultaneous realization of Hasse norm obstructions in \(\Zp^r\)-extensions}
\author{Requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For every prime \(p\) and rank \(r\), we construct a single totally imaginary number field over which all exterior-square relations generated by decomposable wedges can be realized as Hasse norm obstruction systems in \(\Zp^r\)-extensions. This prescribes the obstruction at every finite layer and all transition maps. Conversely every such tower has a system of this form. After adjoining the independent cyclotomic direction, the same limit is realized as an integral direct summand of the unramified Iwasawa coinvariants via commutators. We also give the sharp bound on the obstruction when it vanishes on all finite quotients of smaller generator rank, and realize every allowed limit module at that threshold.
\end{abstract}

\section{The simultaneous realization theorem}
Write
\[
 \nu(F/k)=(k^\times\cap N_{F/k}J_F)/N_{F/k}F^\times
\]
for the knot group of a finite Galois extension, with \(J_F\) the id\`ele group. In an abelian tower all transitions from larger to smaller fields are induced by the identity on representatives in \(k^\times\). Let \(\Gamma=\Zp^r\), with all exterior powers over \(\Zp\). For a tower \(L/k\) with group \(\Gamma\) write \(L_U=L^U\) for \(U\) open in \(\Gamma\).
\begin{theorem}\label{main}
Fix \(p\) and \(r\ge 1\). There is a totally imaginary number field \(k\) and a single abelian pro-\(p\) extension of \(k\), unramified away from \(p\), containing a \(\Gamma\)-extension \(L/k\) for each submodule \(R\subseteq\bigwedge^2\Gamma\) generated by decomposable elements. The extension can be chosen to give, simultaneously for every open subgroup \(U\),
\[
 \nu(L_U/k)\ \cong\
 \frac{\bigwedge^2\Gamma}{R+U\wedge\Gamma},
\]
with the quotient maps as transitions. Conversely every \(\Gamma\)-extension of number fields gives a system of this form. The inverse limit is \(M=(\bigwedge^2\Gamma)/R\), and the standard layers are \(M/p^nM\).
\end{theorem}

For the converse and the transition maps, Tate's description identifies the knot group with the cokernel of
\[
 \bigoplus_v H_2(D_{v,U},\mathbf Z)\longrightarrow
 H_2(\Gamma/U,\mathbf Z),
\]
where \(D_{v,U}\) is the decomposition group at \(v\) in the finite quotient. These identifications commute with the homomorphisms induced by the quotient maps on Galois groups: this is the residuation diagram of Horie and Horie \cite[Section 2, diagram (3) and Lemma 3]{HH}. For finite abelian groups the second integral homology is naturally the exterior square. Also \(D_{v,U}\) is the image of the decomposition group \(D_v\subseteq\Gamma\), and its exterior square is a quotient of \(\bigwedge^2D_v\). It follows that the required relation submodule is
\[
 R_L=\sum_v\operatorname{im}\!\left(\bigwedge^2D_v\longrightarrow
 \bigwedge^2\Gamma\right).
\]
At finite primes away from \(p\), inertia has finite image by local class field theory, hence zero image in the torsion-free group \(\Gamma\); decomposition groups there are procyclic. Archimedean groups contribute zero as well. Consequently the sum is finite, is closed, and is generated by decomposable elements. Taking the cofinal system \(U=p^n\Gamma\) gives the indicated inverse limit by completeness of \(M\).

For realization we first construct independent local coordinate pairs. Choose \(m\ge r+\binom r2\). There is a totally real number field \(F\) of degree \(2m\) in which \(p\) has \(m\) primes, each of local degree two and unramified. Indeed, start over \(\mathbf Q_p\) with a product of \(m\) distinct monic quadratic polynomials defining the unramified quadratic field; one may translate a single such polynomial to obtain distinct factors. Factor degrees and local fields are stable under sufficiently close coefficient approximation (Hensel's lemma and Krasner's lemma). Impose also closeness at the real place to a polynomial with \(2m\) distinct real roots, and an Eisenstein condition at an auxiliary prime; weak approximation on the coefficients gives the desired irreducible polynomial. By weak approximation on \(F\) choose a totally negative element whose squareclass at every prime over \(p\) defines the unramified quadratic extension. Its square root gives a CM quadratic extension \(K/F\), with one prime of \(K\) over each prime of \(F\) above \(p\). Write \(c\) for complex conjugation.

Let \(G\) be the maximal abelian pro-\(p\) Galois group of \(K\) unramified outside \(p\). Global class field theory gives
\[
 \mathcal O_K^\times\otimes\Zp\longrightarrow
 \prod_{v\mid p} U_v\longrightarrow G
 \longrightarrow\operatorname{Cl}(K)(p)\longrightarrow0,
\]
where \(U_v\) is the pro-\(p\) completion of the local units. The class group term is finite. Complex conjugation acts trivially on the rationalized image of global units: for each unit \(u\), \(u/cu\) is a root of unity. Thus projection to the minus eigenspace \(V=(G\otimes_{\Zp}\mathbf Q_p)^-\) identifies that space with the direct sum of the minus parts of the rationalized local units. At each of the \(m\) places the minus part has dimension two over \(\mathbf Q_p\): the local logarithm identifies rationalized units with \(K_v\), whose minus part has dimension one over the quadratic local field \(F_{v|F}\). These arguments work for \(p=2\), since eigenspaces are taken after rationalization.

Let \(Y\) be the image of \(G\) in \(V\), a full free lattice. The inertia image \(J_v\subseteq Y\) at each prime over \(p\) is a rank-two lattice in its own rational summand. A local uniformizer can be taken in \(F_{v|F}\) since \(K_v/F_{v|F}\) is unramified, so its Artin image is \(c\)-fixed and maps to zero in \(Y\); the full decomposition image is therefore exactly \(J_v\). Put \(E=\bigoplus_{v\mid p}J_v\), an open subgroup of \(Y\). In the extension associated to \(Y\), pass to the finite fixed field \(k\) of \(E\). Over \(k\) the group is \(E\), and the decomposition groups above a given \(v\) are still \(J_v\), by intersection and abelianness. Both \(k\) and this ambient extension are fixed before choosing \(R\).

Let \(x_i\wedge y_i\) be decomposable generators of \(R\). No more than \(\binom r2\) of the given generators are required, by taking a basis of \(R/pR\) from their images and applying Nakayama's lemma. Send the two basis vectors of a separate local summand \(J_v\) to \(x_i,y_i\) for each such pair. For each of the \(r\) coordinate vectors of \(\Gamma\) use another summand, mapping it onto the associated coordinate line. Map unused summands to zero. This gives a continuous surjection \(E\twoheadrightarrow\Gamma\). The coordinate-line summands contribute no wedge relations and all the other local relations are exactly the chosen generators. Thus \(R_L=R\), proving Theorem~\ref{main}.

\section{Sharp invisibility in smaller quotients}
A finite abelian \(p\)-group has generator rank \(\dim_{\mathbf F_p}(G/pG)\). In a \(\Gamma\)-extension as above, suppose \(\nu(L_U/k)=0\) whenever \(\Gamma/U\) has generator rank less than \(r\). Then every primitive \(x\in\Gamma\) has \(x\wedge\Gamma\) surjecting onto \(M\). Indeed, the dual of \(M/pM\) is the subspace of alternating forms on \(\Gamma/p\Gamma\) annihilating the image of \(R_L\). A nonzero form with a nonzero radical vector would be detected by the quotient of \(\Gamma/p\Gamma\) by the line generated by that vector. Conversely, if every nonzero form is nondegenerate, duality and Nakayama give the asserted surjectivity for every primitive \(x\). This condition implies the assumed vanishing, since any \(U\) whose image modulo \(p\) is nonzero contains a primitive vector.

More generally if \(s(U)=\max\{a:U\subseteq p^a\Gamma\}\), such a \(U\) contains \(p^{s(U)}x\) for some primitive \(x\). Hence \(U\wedge\Gamma\) has image exactly \(p^{s(U)}M\), simultaneously with quotient transitions. If \(r\) is odd the dual space is zero, because every alternating form in odd dimension is degenerate. If \(r=2d\), the dual space has dimension at most \(d\), because the Pfaffian on it is a homogeneous determinant-root polynomial of degree \(d\) with no nonzero zero, and Chevalley--Warning rules out this situation in more than \(d\) variables. This uses the integral Pfaffian identity for alternating matrices and includes characteristic two.

For sharpness let \(\mathcal O\) be the integer ring of the unramified extension of \(\mathbf Q_p\) of degree \(d\), and identify \(\Gamma\) with \(\mathcal O^2\) additively. The determinant \(\beta:\bigwedge^2_{\Zp}\Gamma\to\mathcal O\) is surjective. Its kernel is generated by \(x\wedge ax\) for \(a\in\mathcal O\): modulo such wedges, polarization gives \(ax\wedge y=x\wedge ay\); wedges on either coordinate axis vanish and the mixed wedges are represented by \(e\wedge bf\), where \(e,f\) are the two module basis vectors. The determinant is inverse to this remaining parametrization. For any \(\Zp\)-submodule \(J\subseteq\mathcal O\), add the decomposable wedges \(e\wedge bf\) for generators \(b\) of \(J\). This produces \(M=\mathcal O/J\), and every primitive \(x\) has a unit coordinate, so \(\beta(x\wedge\Gamma)=\mathcal O\).
\begin{corollary}
For even rank \(2d\), every finitely generated \(\Zp\)-module \(M\) of generator rank at most \(d\) occurs in this construction, with \(\nu(L_U/k)=M/p^{s(U)}M\); all finite quotients of generator rank below \(2d\) satisfy the Hasse norm principle. Taking \(M=\Zp^d\) gives \((\mathbf Z/p^n\mathbf Z)^d\) in each standard layer.
\end{corollary}

\section{Cyclotomic composita and integral commutator splitting}
\begin{theorem}\label{split}
The towers in Theorem~\ref{main} can be chosen, again in one fixed ambient extension over one fixed field for each \(p,r\), so that \(L\) is linearly disjoint from the cyclotomic \(\Zp\)-extension of \(k\). Put \(T=Lk^{\rm cyc}\), \(\Delta=\Gamma\oplus\Zp z\). Then the finite-layer formula for \(T\) is that of Theorem~\ref{main} with \(U\) replaced by the projection of the open subgroup of \(\Delta\) to \(\Gamma\). In particular its limit is \(M\). If \(X(T)\) is the Galois group of the maximal unramified abelian pro-\(p\) extension of \(T\), the natural commutator map from this limit identifies \(M\) with a direct summand of \(X(T)_\Delta\), integrally and including torsion. Inertia above \(p\) generates \(\Delta\).
\end{theorem}

\paragraph{Mixed local coordinates.}
Take a real quadratic field \(F_0\) with \(p\) split into \(P,Q\), then a CM quadratic extension \(K_0/F_0\) split at \(P\) and unramified inert at \(Q\), by weak approximation of squareclasses and signs. Let \(F/\mathbf Q\) be a totally real multiquadratic extension of degree \(m\), a power of two to be chosen large enough in terms of \(r\), with \(p\) completely split and \(F\) disjoint from \(F_0\). It can be built with distinct prime radicands congruent to \(1\) modulo \(8p\), independent of the radicand of \(F_0\). The only quadratic subfield of \(K_0\) is \(F_0\): otherwise \(K_0/\mathbf Q\) would be biquadratic, contrary to the unequal local degrees at \(p\). Thus \(K=K_0F\) has \(J=\operatorname{Gal}(K/K_0)\) elementary abelian of order \(m\). Index the places above \(p\) by \(P_i,cP_i,Q_i\), \(i\in J\), with \(c\) complex conjugation.

Let \(G\) be the maximal pro-\(p\) Galois group over \(K\) unramified outside \(p\), and \(Y\) its maximal torsion-free abelian quotient. The class field sequence in Section 1 identifies the minus part of \(Y\otimes\mathbf Q_p\) with the local minus spaces, of total dimension \(2m\). The real subfield is multiquadratic and satisfies Leopoldt: over \(\mathbf Q_p\) the unit representation has one copy of every nontrivial character, by Dirichlet's theorem and the action on real embeddings. Each sign-character line has a non-torsion unit representative after clearing denominators in the character projector; its logarithm is nonzero at any \(p\)-adic embedding, since the logarithm on local units has torsion kernel. Thus the plus part of \(Y\otimes\mathbf Q_p\) has dimension one and is detected by the cyclotomic character. In particular local inertia maps rationally injectively at each \(p\)-adic prime: its minus direction is independent, and the local plus direction has nonzero cyclotomic character.

At \(P_i\), a generator of the free local units and the uniformizer \(p\) have images \(e_i+z,b_i\), with \(e_i,b_i\) minus and \(z\) a common plus coordinate. At \(cP_i\) the images are \(-e_i+z,-b_i\). At \(Q_j\) the rational decomposition plane is spanned by \(z\) and the minus unit direction \(q_j\): the uniformizer \(p\) has trivial image by conjugation and cyclotomic local reciprocity. These normalization assertions use that the cyclotomic extension of the local fields is totally ramified and the local uniformizer \(p\) acts trivially on it.

The \(e_i,q_j\) are a basis of the minus space, and so are the \(e_i,b_i\). To see the latter, take \(P_1^h=(\alpha)\), \(\alpha_i=i\alpha\). By global reciprocity the \(Q_j\)-minus coordinate of \(b_i\) is proportional to \(-\log_{Q_j}(\alpha_i/c\alpha_i)/(2h)\), with common nonzero constant. Transport all \(Q_j\) to \(Q_1\) by \(j^{-1}\); the matrix depends on \(j^{-1}i\), so is diagonal in the sign-character basis. A zero eigenvalue for \(\chi:J\to\{\pm1\}\) means that \(\prod_i(\alpha_i/c\alpha_i)^{\chi(i)}\) has zero local logarithm. It is a local unit, hence would be a root of unity, contradicting its nonzero valuation \(h\chi(i)\) at \(P_i\). Thus in particular each \(q_j\) has at least one nonzero \(b_i\)-coordinate.

\paragraph{A free integral central model.}
Write \(N=\ker(G\to Y)\). We first justify \(H_2(G,\Zp)=0\). If \(t\) is the number of elementary torsion factors in \(G^{\rm ab}\), its mod \(p\) dimension is \(2m+1+t\). The full \(S\)-ramified Galois group of \(K\), with \(S\) the primes above \(p\) and infinity, has \(p\)-cohomological dimension at most two, and Euler characteristic \(-2m\) with trivial \(\mathbf F_p\) coefficients \cite[Chapter VIII]{NSW}. It follows that its \(H^2\) has dimension \(t\). Inflation from the maximal pro-\(p\) quotient is injective in degree two: an invariant nonzero \(\mathbf F_p\)-valued homomorphism on the kernel would supply a larger pro-\(p\) quotient. The homology coefficient sequence gives \(H_2(G,\mathbf F_p)\twoheadrightarrow G^{\rm ab}[p]\) with kernel \(H_2(G,\Zp)/p\). Finite-coefficient duality and the dimension bound therefore make this kernel zero; a compact pro-\(p\) module equal to its own \(p\)-multiple is zero. The global cohomology input has no real-place exception here, even at \(p=2\).

From the homology five-term sequence the commutator embeds \(\bigwedge^2Y\) into \(N/[G,N]\), with finite cokernel. Quotient by the images of \(N\) intersected with local inertia to get a central extension of \(Y\) unramified over its field \(\widetilde K\). The rational kernel on \(\bigwedge^2Y\) is precisely the sum of the rational local decomposition wedges. Indeed local commutators belong to inertia and to \(N\), giving one inclusion. For the other, lift a local element of \(N\) in inertia to local absolute inertia. Its local abelianized image is a unit and maps to zero in \(Y\), so rational injectivity on local units shows that its pro-\(p\) abelianized image is torsion. A \(p\)-power of the lift is then in the commutator subgroup of the local pro-\(p\) group. In the global central model its image lies in the local wedge image; dividing the resulting relation rationally proves the reverse inclusion. Conjugate inertia choices have identical images in the central kernel.

Scale all \(e_i,b_i,z\) by the same sufficiently large \(p\)-power, preserving their notation. Their span \(E\oplus\Zp z\subset Y\) is an open lattice, where \(E=\bigoplus_i(\Zp e_i\oplus\Zp b_i)\); at \(P_i\) its intersection with the decomposition group is exactly the plane lattice \(\langle e_i+z,b_i\rangle\), and with inertia the line \(\langle e_i+z\rangle\), by the actual scaled local generators and the rational coordinates. Set
\[
 W=\bigwedge^2 E/\langle e_i\wedge b_i:i\in J\rangle.
\]
The displayed generators are distinct exterior basis elements, so \(W\) is free. Projection away from \(z\), followed by the map to \(W\otimes\mathbf Q_p\), kills every local wedge: at \(P_i,cP_i\) it kills \(e_i\wedge b_i\), and at \(Q_j\) the image plane has rank one. Thus it gives a map from the rational central kernel (commutators span it rationally by the finite cokernel above). Quotient by the kernel of its restriction to the integral central kernel. The new central kernel is a lattice containing \(W\), since it is a compact image of a finitely generated module spanning \(W\otimes\mathbf Q_p\).

Choose lifts of \(e_i+z,b_i\) from the actual local decomposition group at each \(P_i\), the first from inertia, and a lift of \(z\). Let \(U_0\) be the closed subgroup generated by these lifts. Their commutators generate exactly \(W\). Ordered products of \(\Zp\)-powers of the lifts followed by elements of \(W\) give all of \(U_0\), by collection of integer products and compactness; the representation is unique by projection to the basis of \(E\oplus\Zp z\). In particular \(U_0\) is open. Its fixed field \(k\) is the desired fixed base. Its abelian subextension \(T_*\) has group \(E\oplus\Zp z\) and is \(k\widetilde K\); cyclotomic restriction is measured by the \(z\)-coordinate. The ambient choices so far do not depend on \(R\).

\paragraph{The split quotient.}
Assign each decomposable generator of \(R\) a pair \((x_i,y_i)\), supplement these by \((0,v_j),(v_j,v_j)\) for each basis vector \(v_j\) of \(\Gamma\), and fill unused pairs with \((0,v_1)\). Choose \(m\ge\binom r2+2r\). Let \(f:E\to\Gamma\) send \(e_i\) to \(x_i\) and \(b_i\) to \(y_i\). Independently rescale the nonzero \(y_i\)'s by units so \(f(q_j)\ne0\) for every \(j\). Such a choice exists: each unwanted equality is a proper affine condition on the unit parameters, since the \(b_i\)-coordinates of each \(q_j\) are not all zero. No relation submodule changes. The maps \(f\) and \(f\oplus 1\) define \(L\) and \(T\); the direct product quotient identifies \(T=Lk^{\rm cyc}\) with the asserted disjointness. The selected \(P_i\)'s give the wedges \((x_i+z)\wedge y_i\); the pairs \((0,v_j)\) give \(z\wedge\Gamma\). All other local groups project either into the corresponding plane or into a rank-one subgroup of \(\Gamma\). Thus \(R_L=R\) and \(R_T=R\oplus(z\wedge\Gamma)\). This proves the finite-layer claims by the functorial calculation of Section 1. The inertia images of the two supplementary pairs include \(z\) and \(v_j+z\) and generate \(\Delta\).

Let \(\omega:\bigwedge^2\Delta\to M\) be projection and quotient. On \(\Delta\times M\), give the product the additional central term \(\sum_{i>j}a_i b_j\omega(d_i\wedge d_j)\) in multiplying \((a,s)(b,t)\), for a basis \(d_i\) of \(\Delta\). Bilinearity gives a pro-\(p\) group with commutator \(\omega\) and central kernel \(M\). Assign the chosen lifts in \(U_0\) to any lifts of their images in this group and map \(W\) to \(M\) via \(\bigwedge^2 f\). The assigned commutators match, since \(e_i\wedge b_i\) maps into \(R\). The ordered-product normal form gives a continuous surjective homomorphism, including when \(M\) has torsion. This quotient is unramified over \(T\): in \(U_0\) inertia injects into the abelian lattice because the central model was already unramified over \(\widetilde K\). Its projection to \(\Delta\) is still injective, by the \(z\)-coordinate at the \(P_i,cP_i\), and by \(f(q_j)\ne0\) on the \(Q_j\)-planes. Inertia in a quotient is the image of inertia.

Finally, in the universal central extension with kernel \(X(T)_\Delta\), a commutator of local decomposition elements lies in inertia and also maps to zero in \(\Delta\); hence it vanishes by unramifiedness over \(T\). Thus \(M\) surjects by commutators onto the commutator image. The explicit unramified central quotient just built supplies a map \(X(T)_\Delta\to M\), whose composite with the commutator map from \(M\) is the identity. This proves the integral direct-summand assertion.

\noindent AI tools used: ChatGPT.
\end{document}